\documentclass[11pt,a4paper]{article}
\usepackage[hmargin=30mm,vmargin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,hyperref}
\definecolor{link}{RGB}{0,0,145}
\hypersetup{hypertexnames=false,unicode=true,colorlinks=true,allcolors=link,
 pdfauthor={Zhongshu Li},
 pdftitle={Gaps and Digital Approximation in Kimberling's Complementary Triple},
 pdfsubject={Combinatorics and number theory},
 pdfkeywords={Kimberling, complementary sequences, gaps, lower density, regular sequences, Lean},
 pdflang={en},bookmarksopen=true,bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{prop}[theorem]{Proposition}
\newcommand{\refn}[1]{\unskip\nobreak\hspace{.06em}\textsuperscript{\normalfont\scriptsize\hyperlink{ref#1}{[#1]}}}
\newcommand{\first}[1]{\hypertarget{cite#1}{}\refn{#1}}
\newcommand{\entry}[2]{\item[\hypertarget{ref#1}{\hyperlink{cite#1}{\normalfont[#1]}}] #2}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\At}{\mathcal A}
\newcommand{\Bt}{\mathcal B}
\newcommand{\Ct}{\mathcal C}
\newcommand{\LL}{\mathcal L}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\repo}{https://github.com/CARL-JOSEPH-LEE/kimberling-gaps}
\newcommand{\code}{\repo/blob/8eab2d1494778e2bf8bb14741ce0657ff858b853}
\newcommand{\gold}{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob}
\newcommand{\third}{\gold/2c52b4845d8c6ebb3f98c3b33ef3610e8df6ff3a/lean/Conjectures/Oeis/KimberlingThirdGapDensity}
\newcommand{\paired}{\gold/870d0e12efa9e2ec1cb924a96a55867a4e76a238/lean/Conjectures/Oeis/KimberlingPairedGapDensity}
\newcommand{\digit}{\gold/4d522d5eec457c0572c2f33e05c77bf6c154e462/lean/Conjectures/Oeis/KimberlingDigitApproximation}
\newcommand{\lean}[3]{\href{#1.lean\##2}{#3}}
\begin{document}
\pdfbookmark[0]{Gaps and Digital Approximation in Kimberling's Complementary Triple}{title}
\begin{center}
\vspace*{3pt}
{\fontsize{18}{22}\selectfont Gaps and Digital Approximation in\\
Kimberling's Complementary Triple\par}
\vspace{10pt}
{\large\hypersetup{urlcolor=black}\href{https://orcid.org/0009-0000-8241-0182}{Zhongshu Li}\par}
\vspace{2pt}
{\normalsize\hypersetup{urlcolor=black}\href{https://www.goldbach.tech/}{Our Goldbach Community}\par}
\end{center}

\begin{abstract}
Clark Kimberling asked whether the gaps $12$, $6$ and $2$ occur infinitely often in the respective columns of a greedy partition of the positive integers. We prove that all three sets of starting indices have positive lower density. A gap of $12$ in the first column forces a gap of $6$ one row earlier in the second, and each such six-gap determines an earlier two-gap in the third, with multiplicity at most two. By a finite resolution argument we find a fixed finite family of affine maps such that, for every $n\ge0$, one of them sends $n$ to the starting value of a paired gap. We also show that a single exponent $0<\sigma<1$ governs approximation of the columns and their counting functions by $k$-regular sequences in every integer base $k\ge2$. For each nonexceptional linear combination, the infimum of the error exponents is $\sigma$ both for regular approximation and for the corresponding linear trend. We formalize the main results and the finite deduction in Lean~4.
\end{abstract}

\section{Three gaps in a greedy partition}\label{sec:intro}
Start with the row $(1,2,3)$. Once row $i$ is complete, let $a_{i+1}$ be the least unused integer at least $2b_i$. Then choose $b_{i+1}$ to be the least positive integer still unused and set $c_{i+1}=a_{i+1}+b_{i+1}$. The first ten rows give
\[
\begin{array}{c|rrrrrrrrrr}
 i&0&1&2&3&4&5&6&7&8&9\\ \hline
 a_i&1&4&10&12&14&17&23&26&30&37\\
 b_i&2&5& 6& 7& 8&11&13&15&18&20\\
 c_i&3&9&16&19&22&28&36&41&48&57
\end{array}
\]
Write $\Delta u_i=u_{i+1}-u_i$. In 2018 Kimberling\first{1} asked whether each of the equations
\[
                 \Delta a_i=12,\qquad \Delta b_i=6,\qquad \Delta c_i=2
\]
has infinitely many solutions. The examples $373,379$ in column $b$ and $746,758$ in column $a$ suggest a connection. They start at indices $205$ and $206$, respectively. The displacement by one is essential.

For $N\ge0$ put $H_a(N)=\#\{0\le i<N:\Delta a_i=12\}$, and define $H_b,H_c$ using the other two equations. Put
\[
 P(N)=\#\{0\le i<N:\Delta b_i=6,\ \Delta a_{i+1}=12\}.
\]
\begin{theorem}\label{th:gap}
There is an integer $K\ge1$ such that, for all $N\ge0$,
\[
 \fl{N/K}\le P(N)=H_a(N+1)\le H_b(N)\le 2H_c(N).
\]
In particular, all three sets of starting indices have positive lower density.
\end{theorem}

The difficult inequality is the first. The entries of the table are determined by two exclusions, at the current minimum and at twice the preceding minimum. They impose restrictions at several scales simultaneously. We prove that among a fixed finite family of integers $qn+r$ at least one must start a paired gap, for \emph{every} $n\ge0$. Only this part of the gap proof uses a computer-assisted exhaustion. A counting argument removes the affine maps, and a local argument transfers the bound to the third column.

\subsection*{The scale of the fluctuations}
Kimberling and Moses\first{2} included the recursion in Table~9 of their study of complementary systems. The same OEIS entries ask about the deviations of $a_i,b_i,c_i$ from $11i/3,11i/6,11i/2$, respectively. Leshner\first{3} proved that all three deviations are unbounded in both directions. His proof uses a bounded error relation between three dilates of the counting function of $b$ and a zero of $1+2^{-s}+3^{-s}$. We use the same elementary counting relation. The size of a deviation alone gives little information about a prescribed single step. Conversely, the local restrictions used to prove Theorem~\ref{th:gap} do not measure the cumulative error in a linear approximation. We give a separate quantitative analysis of that error. We do not resolve the three questions about exact equality with the linear trends.

A reason to ask for a digital description comes from related greedy systems. Fokkink and Joshi\first{4} obtained automatic remainders for a family of complementary sequences built from successive blocks. Ashburn\first{5} treated, among other examples, a triple with ordinary minimum exclusion and $c_i=a_i+b_i+i$. Here the threshold $2b_i$ changes which integers are eligible for $a_{i+1}$ and hence changes the equations for the counts.

Let $A(n),B(n),C(n)$ count entries at most $n$ in the three columns. We use $\N=\{0,1,\ldots\}$. A complex sequence $v$ is \emph{$k$-regular} if the sequences
\[
                n\longmapsto v(k^j n+d),\qquad j\ge0,\quad 0\le d<k^j,
\]
span a finite-dimensional vector space over $\C$. This is the field version of the kernel definition of Allouche and Shallit.\first{6} Equivalently, $v$ belongs to a finite-dimensional space stable under the $k$ maps $v(n)\mapsto v(kn+d)$, $0\le d<k$. Indeed their iterates give exactly the displayed sequences.

For $t>0$ write $u\in\LL_t$ if $u(n)=O(n^s)$ for some $0\le s<t$, with the estimate taken on positive integers. Write $F_k(t,u)$ if $u-v\in\LL_t$ for some $k$-regular $v$.
\begin{theorem}\label{th:power}
There is a single $\sigma\in(0,1)$ such that for every integer $k\ge2$, all $p,q,r\in\C$ and every $t>0$,
\begin{align*}
 F_k(t,pa+qb+rc)&\iff 2p+q+3r=0\ \text{ or }\ t>\sigma,\\
 F_k(t,pA+qB+rC)&\iff p=q=r\ \text{ or }\ t>\sigma .
\end{align*}
Whenever the corresponding approximation exists, the corresponding linear function
\[
       (2p+q+3r)\frac{11n}{6}
       \quad\text{or}\quad
       (3p+6q+2r)\frac{n}{11}
\]
already achieves an error in $\LL_t$.
\end{theorem}

The exceptional weights differ for rows and counts. For example, $a-2b$ is bounded, whereas $A-2B$ cannot be approximated to any exponent below $\sigma$. Outside the two cancellation spaces, the strict inequality in the definition of $\LL_t$ leaves open whether an error $O(n^\sigma)$ is attainable.

The proof has two parts. A weighted estimate on a two-dimensional lattice turns ten finite inequalities into a fluctuation of power size on every interval $[\fl{N/3},N]$ with $N$ sufficiently large. A separate argument shows that regular approximation cannot lower the infimum of the global error exponents. In place of starting with a regular sequence and estimating its sums, as in the asymptotic theory of Heuberger and Krenn,\first{7} we start with an unknown error in a dilation equation and recover a constraint on any possible approximant.

\section{How a gap passes from one column to another}\label{sec:local}
Write $\At,\Bt,\Ct$ for the three sets of values. All minima exist since each row excludes only finitely many values. After row $i$ every positive integer up to $b_i$ has been used. Hence $b$ increases strictly, $b_i\ge i+2$, and the lower limit for the next choice of $a$ increases. Every later choice for $a$ was eligible at the previous choice and differs from it. Together with $a_1=4$ this proves strict increase of $a$. The new sum exceeds both new entries and every earlier sum. The three columns therefore partition the positive integers, and successive sums are at least two apart.

Put $d_i=\Delta b_i$ and $e_i=\mathbf 1_{\Ct}(2b_i)$. Then
\begin{equation}\label{eq:step}
 a_i<2b_i,\qquad a_{i+1}=2b_i+e_i,\qquad
 c_i<3b_i<c_{i+1}=3b_i+d_i+e_i.
\end{equation}
Indeed, given $a_i<2b_i$, only an earlier sum can block either of $2b_i,2b_i+1$, and the two cannot both be blocked. This advances the induction from $a_0<2b_0$. The inequalities for $c$ follow by addition, and show that no later sum can block $2b_i$.

The only possible entry of $\At$ in $\{2u,2u+1\}$, $u\ge1$, comes from $u\in\Bt$. Consequently
\begin{align}
 2u\in\Bt &\iff u\notin\Bt\ \text{ and }\ 2u\notin\Ct,\label{eq:even}\\
 2u+1\in\Bt &\iff 2u+1\notin\Ct\ \text{ and }\
              (u\notin\Bt\ \text{ or }\ 2u\notin\Ct).\label{eq:odd}
\end{align}
Also
\begin{equation}\label{eq:mark}
 \Delta a_{i+1}=2d_i+e_{i+1}-e_i.
\end{equation}
Thus $\Delta a_{i+1}=12$ is equivalent to $d_i=6$ and $e_i=e_{i+1}$. Since $\Delta a_0=3$, this proves $P(N)=H_a(N+1)\le H_b(N)$.

\begin{lemma}\label{lem:cap}
If $x,x+d\in\Ct$ and $d\in\{2,3\}$, then $3\nmid x$. If $d=2$ there is a $u$ such that
\[
 x=3u+2,\qquad u,u+1,u+2\in\Bt,\qquad 2u\in\Ct,\quad 2u+2\notin\Ct.
\]
For $x=b_i$ the bound $d_i\le\Gamma(x)$ holds, where the values of $\Gamma$ on the residue classes $0,1,\ldots,5$ modulo six are respectively
\[
                            3,\ 8,\ 3,\ 6,\ 5,\ 4.
\]
\end{lemma}
\begin{proof}
The two sums must be successive. They cannot start at $c_0=3$ since $c_1=9$. If they are $c_{i+1},c_{i+2}$, then
\[
                 d=2d_i+d_{i+1}+e_{i+1}-e_i.
\]
It follows that $d_i=1$ and $x=3b_i+1+e_i$. If $d=2$, also $d_{i+1}=1$, $e_i=1$ and $e_{i+1}=0$.

Say that a pair beginning at $y$ is occupied if $\{y,y+1\}$ meets $\Ct$. When pairs beginning at $y,y+2$ are both occupied, $3\nmid y$. Indeed the two sums are either two or three apart starting at $y$, or two apart starting at $y+1$. In the last case $y+1\equiv2\bmod 3$. By \eqref{eq:odd}, absence of $y+1$ from $\Bt$ forces occupation when $y\ge2$ is even. In particular every eight consecutive integers starting at an integer at least four meet $\Bt$. Otherwise four successive odd omissions force four occupied pairs, and the first three pair starts exhaust the residues modulo three.

Suppose first that $x$ is even and $d_i>3$. Then $x+1$ is a sum since $x$ is not. The next pair must contain $x+3$ as a sum, so $x\equiv1\bmod 3$. A gap exceeding five would also force occupation at $x+4$, impossible since $3\mid x+2$. For $x$ odd, a gap exceeding four forces occupation at $x+1,x+3$, excluding $x\equiv2\bmod 3$. A gap exceeding six forces occupation also at $x+5$, excluding $x\equiv0\bmod 3$. Four successive occupied pairs are impossible. These are the stated six bounds.
\end{proof}

\begin{lemma}\label{lem:transfer}
For every $i$ with $\Delta b_i=6$ there is a $j<i$ with $\Delta c_j=2$ and
\[
            b_i=2\fl{c_j/2}-1\qquad\text{or}\qquad b_i=2b_j-3 .
\]
Consequently $H_b(N)\le 2H_c(N)$ for every $N$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:cap} forces $b_i=2r-1$ to be odd. We have $r\ge3$ since $b_0=2$ and $3\in\Ct$. The five integers $2r,\ldots,2r+4$ are missing from $\Bt$. Each of the first two pairs contains exactly one sum and one entry of $\At$, since neither column can take both positions. In particular $r,r+1$ occur consecutively in $b$, say at indices $l,l+1$.

If the sums differ by two they are $c_j,c_{j+1}$ with $\fl{c_j/2}=r$. As $c_{j+1}<b_{i+1}<c_{i+1}$, this gives the first alternative. The only other possibility is $2r,2r+3$. Now $2r+4$ cannot be a sum, so \eqref{eq:even} gives $r+2\in\Bt$. Thus
\[
  (a_{l+1},b_{l+1})=(2r+1,r+1),\qquad
  (a_{l+2},b_{l+2})=(2r+2,r+2).
\]
Their sums differ by two. Take $j=l+1$, which is less than $i$ since $r+1<2r-1$. Finally, each of the displayed formulas recovers at most one $i$ from $j$ by strict increase of $b$.
\end{proof}

The example from the introduction uses the second alternative. Between $373$ and $379$ the two sums are $374$ and $377$. They differ by three, yet their positions force a two-gap farther back. The consecutive values $187,188,189$ in $b$ give $c_{101}=563$ and $c_{102}=565$.

\section{Forcing a paired gap}\label{sec:proof}
Call $x=b_i$ \emph{marked} if $d_i=6$ and $\mathbf 1_{\Ct}(2x)=\mathbf 1_{\Ct}(2x+12)$. By \eqref{eq:mark}, $P(N)$ counts the indices $i<N$ for which $b_i$ is marked.

\begin{lemma}\label{lem:maps}
There is a finite nonempty family of affine maps $n\mapsto qn+r$ with integer $q\ge1$, $r\ge4$, such that for every $n\in\N$ at least one of their values is marked.
\end{lemma}

We first describe the arithmetic used to prove the lemma. The doubling rules \eqref{eq:even}--\eqref{eq:odd} describe which positions a first-column entry may occupy. To track a sum we must also locate the two consecutive $b$-values from which it came.

\subsection*{Locating a sum}
Let $u\ge4$ and $w\ge0$ be integers. If $3u+w\in\Ct$, there is a unique $\ell$ such that $c_{\ell+1}=3u+w$, since $3u+w>c_0$. With $p=b_\ell$ and $v=b_{\ell+1}$ we have
\begin{equation}\label{eq:origin}
             3p<3u+w=2p+v+e_\ell<3v .
\end{equation}
We use three tests with $k$ a nonnegative integer. Only the first two assume $3u+w\in\Ct$ at the outset.
\begin{enumerate}
\item If $0<w\le3k+3$ and
\[
  \Gamma(u-1)+1<w+3,\qquad\Gamma(u-2)+1<w+6,
\]
then $p\in[u,u+k]$. The upper bound follows from $3p<3u+w$. The two tests exclude $u-1,u-2$, and $p\le u-3$ would give $3u+w\le3p+9\le3u$.
\item If $w\le3k$ and $[u,u+k)$ contains no element of $\Bt$, then $[u,u+w]$ contains none. Indeed $p<u+k$ forces $p<u$. Equation~\eqref{eq:origin} now gives $v\ge u+w+1$.
\item Suppose $u=b_i$, $3k<w\le3k+3$ and $u+1,\ldots,u+k$ are absent from $\Bt$. Then $3u+w\in\Ct$ if and only if $d_i=w-e_i$. In fact $3u<3u+w\le3b_{i+1}$, and $c_{i+1}$ is the only sum in $(3u,3b_{i+1}]$. The converse holds even without the omissions, by \eqref{eq:step}.
\end{enumerate}

\begin{proof}[Proof of Lemma~\ref{lem:maps}]
Fix $n$. Introduce two Boolean variables for each label $(q,r)$ in the \href{\paired/Directory.lean\#L46-L99}{tables}. They record membership of $qn+r$ in $\Bt$ and in $\Ct$. The labels are formal. If two different labels have the same value at a particular $n$, their variables may simply take the same truth values.

The family in the lemma consists of the origins used by rule~11 below. Suppose none is marked. A clause is a disjunction of literals, each either a variable or its negation. For example, if $B_x,C_x$ denote membership at $x$, the first doubling rule gives
\[
 (\neg B_{2u}\vee\neg B_u),\quad
 (\neg B_{2u}\vee\neg C_{2u}),\quad
 (B_u\vee C_{2u}\vee B_{2u}).
\]
The middle clause is disjointness. At an origin $u$ and for a bit $e$, the clause for rule~11 is
\[
 \neg B_u\vee\neg B_{u+6}\vee\bigvee_{i=1}^{5}B_{u+i}
       \vee(C_{2u}\ne e)\vee(C_{2u+12}\ne e).
\]
We identify truth values with $0,1$. If this clause failed, $u$ would be marked.

Here is the complete list of sources of clauses, with the rule numbers used in the \href{\code/scripts/replay.py\#L43-L111}{integer checker}. All positions in a rule are affine functions of $n$. A residue test is used only when the slope is divisible by the modulus. For an undetermined class the upper bound $8$ may replace $\Gamma$.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Rules & Reason\\
\midrule
0--2 & Disjointness, the eight-position bound, separation of sums\\
3, 9, 10 & Lemma~\ref{lem:cap}, including impossibility of two successive two-gaps\\
4--8 & The two doubling rules\\
11 & Absence of a mark with the specified bit\\
12 & An upper bound for the next gap from Lemma~\ref{lem:cap}\\
13, 20 & The first and second consequences of \eqref{eq:origin}, respectively\\
14--17 & The third consequence and its converse\\
18, 19 & The three entries and two bits forced by a two-gap\\
\bottomrule
\end{tabular}
\end{center}
For rules 14--16 the required gap $w-e_i$ must be positive and at most $\Gamma(u)$, its endpoint must belong to $\Bt$, and all intervening positions must be absent. Rule~17 inserts the sum when the endpoint and omissions specify that gap.

The remaining argument is a finite deduction. The \href{\paired.lean\#L92-L365}{resolution proof} and its tables are part of the proof. To specify the computation independently of the search, we give the verification algorithm. Each clause is stored as a set of signed integers. In a label of zero-based index $j$, the two variables have numbers $2j+1$ and $2j+2$.
\begin{enumerate}
\item Decode the $12\,701$ distinct labels. Reconstruct all $36\,756$ initial clauses from the rule records, checking the affine coordinates and side conditions. Compare the resulting sets with the initial stored rows. Rule~11 occurs $731$ times at $724$ distinct origins. Each record tests one specified bit, so both bits need not be tested at every origin.
\item Process the $200$ blocks in order. Each chain begins with a previously established clause. Each step names another established clause and fixes their order $L,R$. Find the unique $p>0$ with $-p\in L$, $p\in R$. Replace the pair by
\[
                    (L\setminus\{-p\})\cup(R\setminus\{p\}).
\]
The result is true whenever both parents are true, by considering the two truth values of $p$. Retain the end of each chain for later use in the block.
\item Compare every exported clause with its stored row before allowing it in a later block. The $103\,094$ chains use $1\,549\,225$ resolution steps and export $75\,862$ rows. The last row is empty.
\end{enumerate}
The empty clause cannot be true. The contradiction holds for the arbitrary $n$ chosen above. The \href{\code/scripts/replay.py\#L114-L236}{replay} checks these counts with integer operations. The Lean proof checks the rules and the deduction in the kernel. Its \href{\paired/Directory.lean\#L107-L134}{counting argument} allows all $16\,384$ label slots, replacing unusable labels by $(1,4)$. Enlarging the family this way affects only the choice of $K$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:gap}]
Index the maps of Lemma~\ref{lem:maps} by $j=1,\ldots,M$, and set $L=\sum_j(q_j+r_j)$. For each integer $0\le n<Mm$ choose a pair $(j,i)$ with $b_i=q_j n+r_j$ marked. Then $i<b_i\le LMm$. The pair determines $n$ since $q_j>0$, so at least $m$ distinct indices $i$ occur. Thus $P(Km)\ge m$ with $K=LM+1$. Take $m=\fl{N/K}$ and use monotonicity. Equation~\eqref{eq:mark} and Lemma~\ref{lem:transfer} give the rest. In particular the three lower densities are at least $1/K,1/K,1/(2K)$, respectively. This argument does not assert that any of the three densities exists as a limit.
\end{proof}

\section{The discrepancy on a multiplicative interval}\label{sec:osc}
For a sequence $v$ define
\[
     Dv(n)=v(n)+v(\fl{n/2})+v(\fl{n/3}),\qquad
     g(n)=6n-11B(n)-4.
\]
We need a power lower bound for $g$ and a sublinear bound on how fast it can change. Both use the bound on $Dg$. For the first we also need a finite computation, and for the second a bound on $\Delta g$.

\begin{lemma}\label{lem:err}
Both $A(n)-B(\fl{n/2})$ and $C(n)-B(\fl{n/3})$ lie in $\{0,1\}$. For $n>0$ their sum belongs to $\{1,2\}$. In particular
\begin{equation}\label{eq:res}
 R(n)-11\le Dg(n)\le R(n),\qquad
 R(n)=10-3(n\bmod 2)-2(n\bmod3) \quad(n>0).
\end{equation}
We have $|Dg|,|\Delta g|\le12$ everywhere. If $\widetilde g$ agrees with $g$ except for $\widetilde g(0)=0$, then $|D\widetilde g|\le10$.
\end{lemma}
\begin{proof}
The first assertions about the individual corrections follow by interlacing in \eqref{eq:step}. For example if exactly $j$ values $2b_i$ are at most $n$, then $A(n)$ is $j$ or $j+1$. If $n>0$ and $A(n)=j$, then $j\ge1$ and $2b_{j-1}\le n<a_j\le2b_{j-1}+1$. Hence $n=2b_{j-1}$ is a sum, say $c_l$. Since $c_l<3b_l$, we have $B(\fl{n/3})\le l<C(n)$. This proves the assertion about the sum of the corrections. Substituting $A+B+C=n$ gives \eqref{eq:res}. Finally $Dg(0)=-12$, $B$ has steps zero or one, and the modified residual at $0,1,2$ is $0,2,-1$, respectively.
\end{proof}

\begin{prop}\label{prop:big}
There is an $s>0$ such that for every $N\ge667656$ there is an integer $i$ with
\[
        \fl{N/3}\le i\le N,\qquad |g(i)|>5i^s.
\]
\end{prop}

Power growth can also be deduced from Leshner's estimates.\refn{3} To see the connection, put $Q(x)=B(\fl{x})-6x/11$ and take his zero $z$ of $1+2^{-z}+3^{-z}$ with $\rho=\operatorname{Re}z>0.73$. At $T=12288$ his estimates give
\[
  |F(T)|\ge5.228,\qquad F(X)=\sum_{d=2,3}\int_1^d Q(Xv/d)v^{-z-1}\,dv .
\]
Integrate $\sum_{d=1}^3 Q(Tv/d)$ against $v^{-z-1}$ from $1$ to $y\ge1$. Changing variables in each term cancels the common integral by the equation for $z$. The integrand before weighting has modulus at most three, so $|F(T)-y^{-z}F(Ty)|\le3/\rho<4.11$. Consequently, for $X\ge T$,
\[
  1.118(X/T)^\rho\le |F(X)|\le(\log 6)\sup_{X/3\le x\le X}|Q(x)|.
\]
Since $g(\fl{x})=-11Q(x)-6(x-\fl{x})-4$, this gives power growth on each such interval. The stated conclusion in Leshner's proof is unboundedness.

We give an independent proof of Proposition~\ref{prop:big} using only real weights on a lattice. It does not require a complex zero.

\begin{lemma}\label{lem:grid}
Let $S,U$ denote the two forward coordinate shifts on $\Z^2$ and let
\[
       P_-=I+\alpha S^{-1}+\beta U^{-1},\qquad
       P_+=I+\alpha S+\beta U,\qquad \alpha,\beta\in[-1,1].
\]
If $f$ is a bounded real array and $\|P_- f\|_\infty\le1$, then
$|(P_+^3 f)(0,0)|\le265$.
\end{lemma}

\begin{proof}
Restrict $f$ to $[-l,l]^2$ and take cyclic shifts on this square, with $l>3$ to be chosen. Write $P=P_-$, $Q=P_+$ for these finite operators, and use the ordinary Euclidean norm. We have $P=Q^*$ and $PQ=QP$, so $\|Pv\|=\|Qv\|$. Write $\delta$ for the unit mass at the origin. Choose $u$ so that $Qu$ is the orthogonal projection of $\delta$ onto the range of $Q$. Then $PQu=P\delta$. For $h=Pu$ we obtain
\[
                     Qh=P\delta,\qquad \|h\|=\|Qu\|\le1 .
\]
Thus $\langle Pf,P^2h\rangle=\langle f,P^3\delta\rangle=(Q^3f)(0,0)$. The last expression is unchanged by periodization since $l>3$.

To control the edges, let $X,Y$ multiply an entry at $(i,j)$ by $1+|i|,1+|j|$, respectively, and put $Z=XY$. The weight of $X$ changes by at most one across a horizontal edge, including the seam, and is constant on vertical edges. The same holds for $Y$ on vertical edges. For $L=X,Y,Z$ respectively put
\[
 e_X(v)=e_Y(v)=\|v\|,\qquad e_Z(v)=\|Xv\|+\|Yv\|.
\]
The commutators of $L$ with either $P$ or $Q$, applied to $v$, have norm at most $e_L(v)$. Indeed each shift contributes its weight difference times the shifted vector, with coefficient of modulus at most one. It follows that
\[
 \|LPv\|\le\|LQv\|+2e_L(v),\qquad
 \|LPv\|\le3\|Lv\|+e_L(v)\le5\|Lv\|.
\]
The first bound uses $\|PLv\|=\|QLv\|$. Apply it first with $v=h$ and $L=X,Y$, then with $v=Ph$ and $L=Z$. Since $L\delta=\delta$ and $QPh=P^2\delta$, the second bound gives
\[
 \max\{\|XPh\|,\|YPh\|\}\le5+2=7,\qquad
 \|ZP^2h\|\le25+2(7+7)=53.
\]
Let $M=\|f\|_\infty$ on the infinite grid. The cyclic $Pf$ is bounded by one except along the two incoming edges, where $3M$ suffices. As $\sum_{i\in\Z}(1+|i|)^{-2}\le4$, we have
\[
            \|Z^{-1}Pf\|^2\le16+\frac{72M^2}{(l+1)^2}\le25
\]
for large $l$. Cauchy--Schwarz in the weighted pairing now gives $5\cdot53=265$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:big}]
Let $Tv(n)=v(n)+v(2n)+v(3n)$ and $m=24728$. We first establish
\begin{equation}\label{eq:seed}
                    T^3\widetilde g(m)\le-3837.
\end{equation}
For reproducibility, compute $g(n)$ for $n\le686$ by the defining recursion up to $b_{366}=687$. Set $L(n)=U(n)=g(n)$ on this initial interval. For $n>686$ set
\begin{align*}
 L(n)&=R(n)-11-U(\fl{n/2})-U(\fl{n/3}),\\
 U(n)&=R(n)-L(\fl{n/2})-L(\fl{n/3}).
\end{align*}
Equation~\eqref{eq:res} gives $L(n)\le g(n)\le U(n)$. The following two blocks list the ten multipliers, their multiplicities in $T^3$, and the resulting upper bounds.
\begin{center}
\small
\begin{tabular}{@{}crr@{\qquad\qquad}crr@{}}
\toprule
$j$ & Weight & $U(jm)$ & $j$ & Weight & $U(jm)$\\
\midrule
1&1&1129 & 8&1&$-1753$\\
2&3&$-1280$ & 9&3&5100\\
3&3&$-1896$ &12&3&$-4778$\\
4&3&2328 &18&3&$-6780$\\
6&6&4187 &27&1&$-6417$\\
\bottomrule
\end{tabular}
\end{center}
Their weighted sum is $-3837$. Only the inequality in \eqref{eq:seed} will be used.

For $t=m2^i3^j$ define
\[
 f_s(i,j)=\frac{\widetilde g(\fl t)}{10t^s},\qquad
             \alpha=2^{-s},\quad\beta=3^{-s}.
\]
At $s=0$, the absolute value of $(P_+^3 f_s)(0,0)$ is at least $3837/10>265$. The expression involves only ten values, so fix $s>0$ sufficiently small that the strict inequality persists.

Now take any $N\ge27m$ and set $\widetilde g(n)$ to zero for $n>N$ in the definition of $f_s$. This makes the array bounded, since it also vanishes for $t<1$. The ten values are unchanged. For $\fl t\le N$, $P_- f_s$ is $D\widetilde g(\fl t)/(10t^s)$, of absolute value at most one by Lemma~\ref{lem:err}, including the zero numerator for $t<1$. This uses $\fl{\fl t/d}=\fl{t/d}$ for positive integers $d$.

When $\fl t>N$, at most two terms survive, with indices in $[\fl{N/3},N]$. If $|g(i)|\le5i^s$ throughout this interval, each contributes at most $1/2$ in absolute value. We would have $\|P_- f_s\|_\infty\le1$, contrary to Lemma~\ref{lem:grid}. Now $27m=667656$, as required.
\end{proof}

\begin{lemma}\label{lem:mod}
There exists $0<\theta<1$ such that, for integers $i,j\ge0$, $w\ge1$,
\[
           |i-j|\le w+1 \quad\Longrightarrow\quad
           |g(i)-g(j)|+24\le60w^\theta .
\]
\end{lemma}
\begin{proof}
Choose $\theta<1$ close enough to one that $2^{-\theta}+3^{-\theta}\le1$. The step bound in Lemma~\ref{lem:err} handles $w=1,2$. For $w\ge3$ the arguments after division by $d=2,3$ and rounding down differ by at most $\fl{w/d}+1$. Subtract the residual equations at $i,j$. The residuals cost at most $24$. Applying induction at the two smaller widths gives
\[
 |g(i)-g(j)|+24\le 24+24+\sum_{d=2,3}(60\fl{w/d}^{\theta}-24)
                       \le60w^\theta .\qedhere
\]
\end{proof}

Define
\begin{equation}\label{eq:sigma}
                  \sigma=\inf\{t>0:g\in\LL_t\}.
\end{equation}
The modulus with $j=0$ gives $\sigma\le\theta<1$. The indices in Proposition~\ref{prop:big} tend to infinity with $N$, so $\sigma\ge s>0$. Moreover,
\begin{equation}\label{eq:critical}
                      g\in\LL_t\quad\Longleftrightarrow\quad t>\sigma .
\end{equation}
Indeed, the defining set is upward closed and has no least member. A bound with exponent $b<t$ also witnesses membership at $(b+t)/2$.

\section{Why a regular approximant cannot help}\label{sec:digital}
We now leave the particular partition. The next lemma applies to any sequence with a sufficiently small error in the same dilation equation.

\begin{lemma}\label{lem:reflect}
Let $k\ge2$ and $t>0$. If $u:\N\to\C$ has bounded successive differences and $Du\in\LL_t$, then
\[
                       F_k(t,u)\quad\Longrightarrow\quad u\in\LL_t .
\]
\end{lemma}

The approximant need not have bounded successive differences. We keep two representatives of one class modulo $\LL_t$, one with controlled differences and one with a finite-dimensional kernel span. The first will produce a nonzero continuous function and the second will restrict its translates.

\subsection*{Passing to a continuous function}
Set $R=k^t$. A useful equivalent description of $h\in\LL_t$ is
\begin{equation}\label{eq:box}
 \max_{0\le n\le k^j}|h(n)|\le C a^j\quad(j\ge0)
                \quad\text{for some }C\ge0,\quad 1\le a<R .
\end{equation}
For a bound of exponent $s<t$, take $a=k^s$ and include $h(0)$ in the constant. Conversely, for $k^j\le n<k^{j+1}$ apply \eqref{eq:box} at $j+1$ to obtain exponent $\log_k a$. In particular $\LL_t$ is a vector space stable under $T_0h(n)=h(kn)$.

\begin{lemma}\label{lem:profile}
Suppose $v\notin\LL_t$ has bounded successive differences, $Dv\in\LL_t$ and $T_0v-zv\in\LL_t$ for some $z\in\C$. Then $|z|\ge R$, and
\[
                 H(x)=\lim_{j\to\infty}z^{-j}v(\fl{k^j x}),\qquad x\ge0,
\]
is continuous and nonzero somewhere on $(0,\infty)$. It satisfies
\begin{equation}\label{eq:shape}
         H(kx)=zH(x),\qquad H(x)+H(x/2)+H(x/3)=0.
\end{equation}
\end{lemma}
\begin{proof}
The bounded increments allow us to pass from the zero digit to all digits in \eqref{eq:box}. For $0\le d<k$ and $0\le n\le k^j$,
\begin{equation}\label{eq:scaled}
                       |v(kn+d)-zv(n)|\le Ca^j
\end{equation}
with the same $C,a$ for all $d$. If $|z|<R$, choose $\max(a,|z|)<b<R$. Taking $L\ge\max(|v(0)|,|v(1)|,C/(b-|z|))$ and dividing the argument by $k$ gives $\max_{n\le k^j}|v(n)|\le Lb^j$ by induction. This contradicts the assumption.

On $[0,k^l]$ the difference between successive approximants for $H$ is bounded by $(Ca^l/|z|)(a/|z|)^j$ by \eqref{eq:scaled}. The convergence is uniform there. Whenever $|x-y|<k^{-j}$, the floors at step $j$ differ by at most one. Hence the difference between the two $j$th approximants is bounded by the increment bound times $|z|^{-j}$. Together with the uniform tail estimate this proves continuity. If $H$ vanished on $(0,\infty)$ the tail from step zero at each integer $1\le n\le k^l$ would give $|v(n)|\le Ca^l/(|z|-a)$, again a contradiction. The first identity in \eqref{eq:shape} follows by shifting $j$, and the second by taking limits in $Dv$ using \eqref{eq:box} and the identity for successive floors.
\end{proof}

Assume $F_k(t,u)$ and choose a regular approximant with kernel span $V$. Let $\mathcal U$ be the space of sequences with bounded increments and residual under $D$ in $\LL_t$. The operator $T_0$ preserves $\mathcal U$, since $k\fl{n/d}$ and $\fl{kn/d}$ differ by less than $k$ for $d=2,3$. Suppose for a contradiction that $u\notin\LL_t$. Put
\[
       W=V\cap(\mathcal U+\LL_t).
\]
The approximant belongs to $W\setminus\LL_t$. The induced operator on the nonzero finite-dimensional complex space $W/(W\cap\LL_t)$ has an eigenvector. Take a representative $w\in W$, eigenvalue $z$, and choose $v\in\mathcal U$ with $w-v\in\LL_t$. Then $v\notin\LL_t$ and $T_0v-zv\in\LL_t$. Lemma~\ref{lem:profile} supplies $H$.

For $0<y<1$ the sequence $n\mapsto H(n+y)$ belongs to $V$. Indeed it is the pointwise limit of
\[
                    n\longmapsto z^{-j}w(k^j n+\fl{k^j y}).
\]
Replacing $v$ by $w$ is allowed by \eqref{eq:box}, and each displayed sequence belongs to $V$. To see that $V$ is closed under pointwise limits, choose finitely many coordinate evaluations separating its elements. Such a choice exists by decreasing the dimension of the common kernel until it vanishes. The chosen evaluations determine all coordinates by linear maps.

We will use the following consequence. The translates $n\mapsto H(n+y)$ for $0<y<\epsilon$ lie in a common finite-dimensional space for some $\epsilon>0$. This property persists under linear combinations and under $H(x)\mapsto H(mx)$ for positive integers $m$. For the latter take $y<\epsilon/m$ and restrict each sequence to the subsequence with indices $mn$.

\subsection*{A second dilation equation}
\begin{lemma}\label{lem:adjoint}
Let $H$ be continuous, with the finite-dimensional translate property just established. If $H$ satisfies \eqref{eq:shape} with $|z|>1$, put $\eta=-2\log|z|/\log k$, $\alpha=2^\eta$ and $\beta=3^\eta$. Then, for $x>0$,
\[
     H(x)+\alpha H(2x)+\beta H(3x)=0,\qquad
     \alpha H(4x)+(1+\alpha-\beta)H(2x)+H(x)=0.
\]
\end{lemma}
\begin{proof}
Denote the first left side by $U(x)$. It satisfies \eqref{eq:shape} since dilations commute. For $d=1,2,3$ the function
\[
       J_d(v)=e^{\eta v}\operatorname{Re}
                    \big(\overline{H(e^v)}\,U(e^v/d)\big)
\]
has period $\log k$ since $k^\eta|z|^2=1$. The sum of the three functions vanishes. Replacing $v$ by $v+\log d$ in the $d$th summand preserves its integral over one period. The shifted sum is $e^{\eta v}|U(e^v)|^2$. Its integral is zero, so continuity gives $U=0$. In $U(x)+U(2x)$ use $H(6x)+H(3x)=-H(2x)$ to obtain the second identity.
\end{proof}

\subsection*{The obstruction from translates}
Write $S_dH(x)=H(dx)$ for $x>0$. Factor the quadratic in $S_2$ from Lemma~\ref{lem:adjoint} over $\C$. For a root $\lambda$ take $G=(S_2-\lambda I)H$ if this is nonzero, and otherwise take $G=H$. The factorization makes $G$ an eigenfunction of $S_2$. The first identity makes it an eigenfunction of $S_3$ as well. Neither eigenvalue vanishes since both dilations are invertible. The function $G$ retains the second equation in \eqref{eq:shape} and the finite-dimensional property of the translates.

For any such simultaneous continuous eigenfunction,
\begin{equation}\label{eq:character}
                    G(xy)G(1)=G(x)G(y)\quad(x,y>0).
\end{equation}
Indeed this holds for $y=2^i3^j$ with $i,j\in\Z$. These numbers are dense in $(0,\infty)$ since $\log2/\log3$ is irrational. For example the pigeonhole principle gives nonzero integer combinations of the logarithms arbitrarily close to zero, whose multiples approximate any real number. Thus continuity gives \eqref{eq:character}. Taking $x=y$ at a nonzero value shows $G(1)\ne0$, and taking $y=1/x$ gives nonvanishing everywhere.

Put $g_0(v)=G(e^v)$ and $I(v)=\int_0^v g_0(w)\,dw$. Choose $a$ with $I(a)\ne0$, possible since $I'(0)\ne0$. From \eqref{eq:character},
\[
               g_0(v)I(a)=g_0(0)\big(I(v+a)-I(v)\big).
\]
Thus $g_0$ is differentiable and $g_0'=\gamma g_0$ with $\gamma=(g_0(a)-g_0(0))/I(a)$. Equivalently $xG'(x)=\gamma G(x)$. If $\gamma$ were a nonnegative integer, then $G(x)=G(1)x^\gamma$ and \eqref{eq:shape} would imply $1+2^{-\gamma}+3^{-\gamma}=0$.

\begin{proof}[Conclusion of the proof of Lemma~\ref{lem:reflect}]
The evaluation functionals on the space containing the translates of $G$ are linearly dependent once we take more than its dimension. Consequently for some nonempty finite $J\subset\N$ and nonzero coefficients $b_n$ we have
\[
                     \sum_{n\in J} b_nG(n+y)=0
                      \qquad(0<y<\epsilon).
\]
Fix $m\in J$. Apply the operator $\gamma^{-1}(m+y)\frac{d}{dy}-1$. It replaces $G(x)$ by $G(x)/x$ and each coefficient $b_n$ by $(m-n)b_n$. Exactly one term disappears. The new function satisfies the same differential equation with $\gamma-1$ in place of $\gamma$. Since $\gamma\notin\N$, we can repeat until only one term remains, contradicting nonvanishing. This rules out $u\notin\LL_t$.
\end{proof}

\section{The two exceptional spaces}\label{sec:finish}

The discrepancy of a row is a sample of $g$ at a moving index. For the counting functions a different issue arises. Two copies of $g$ at different scales might cancel. We first exclude such cancellation.

\begin{lemma}\label{lem:ind}
Let $t>0$ and let $u:\N\to\R$ have bounded increments, $Du\in\LL_t$ and $u\notin\LL_t$. Write $Ju(n)=u(\fl{n/2})$. Then
\[
      \lambda u+\mu Ju\in\LL_t,\quad \lambda,\mu\in\C
                      \quad\Longrightarrow\quad \lambda=\mu=0 .
\]
\end{lemma}
\begin{proof}
Restrict to even arguments. If $\lambda=0$, this gives the result. Otherwise $u(2n)-zu(n)\in\LL_t$ with $z=-\mu/\lambda$. Subtracting the conjugate relation shows that $z$ is real. Lemma~\ref{lem:profile} with $k=2$ gives a nonzero real $H$ with $|z|\ge2^t>1$. The backward equation at $3x$ yields
\[
                        (z+1)H(3x)=-zH(x).
\]
Hence $H$ is an eigenfunction for both dilations and satisfies \eqref{eq:character}. But $H(x)H(1)=H(\sqrt x)^2>0$ for every $x>0$, contradicting the backward equation at one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:power}]
The sum of two finite-dimensional digit-stable spaces is again such a space. Affine sequences are regular since $1,n$ span a digit-stable space. We can therefore add an affine sequence, multiply by a nonzero scalar or add a bounded error without changing $F_k(t,\cdot)$.

\smallskip\noindent\emph{Counting functions.}
For $W=pA+qB+rC$, Lemma~\ref{lem:err} and $A+B+C=n$ give
\begin{equation}\label{eq:count}
 (3p+6q+2r)n-11W(n)=(q-r)g(n)+(p-r)Jg(n)+O(1).
\end{equation}
Indeed $6n-11B(n)=g(n)+4$ and $3n-11A(n)=Jg(n)+O(1)$. Call the sum of the two $g$-terms $w$. Both its increments and $Dw$ are bounded, since integer floor divisions commute. By Lemma~\ref{lem:reflect}, $F_k(t,W)$ holds precisely when $w\in\LL_t$. If $g\in\LL_t$ this follows at once. Otherwise Lemma~\ref{lem:ind} forces $p=q=r$, in which case $W(n)=pn$. Equation~\eqref{eq:critical} proves the second classification and \eqref{eq:count} gives its linear approximant.

\smallskip\noindent\emph{Rows.}
Put $u(n)=6b_n-11n$. Since $B(b_n)=n+1$,
\begin{equation}\label{eq:sample}
                        u(n)=g(b_n)+15.
\end{equation}
The gaps of $b$ are bounded by eight. Thus $b_n\le 8n+2$, and each $j\ge0$ lies within eight of $b_{B(j)}$, with $B(j)\le j$. Using bounded increments of $g$ in \eqref{eq:sample} in both directions gives
\[
                          u\in\LL_t\iff g\in\LL_t.
\]
We show that $F_k(t,u)$ forces $u\in\LL_t$. Assume $F_k(t,u)$ and suppose for now that $u\in\LL_\rho$, say $u(n)=O((n+1)^{\delta})$ with $0\le\delta<\rho$. For $d=2,3$ put $l=\fl{n/d}$. The two indices $b_l$ and $\fl{b_n/d}$ need not coincide, but
\[
 6d\big(b_l-\fl{b_n/d}\big)=d\,u(l)-u(n)-11(n\bmod d)+6(b_n\bmod d).
\]
Their distance is $O((n+1)^{\delta})$. The modulus in Lemma~\ref{lem:mod} at an integer width of this order gives
\[
             Du(n)=Dg(b_n)+45+O((n+1)^{\delta\theta}).
\]
Hence $Du\in\LL_{\rho\theta}$. Since $u$ has bounded increments, Lemma~\ref{lem:reflect} applied at $\max(t,\rho\theta)$ gives $u\in\LL_{\max(t,\rho\theta)}$. Start with $\rho=\max(t,2)$ and iterate, keeping the same approximant throughout. After $j$ steps the threshold is $\max(t,2\theta^j)$, equal to $t$ for large $j$. The converse uses the zero approximant.

Finally \eqref{eq:step} and the bounded gaps give $a_n=2b_n+O(1)$. Thus
\[
 pa_n+qb_n+rc_n-(2p+q+3r)\frac{11n}{6}
                 =\frac{2p+q+3r}{6}\,u(n)+O(1).
\]
The first classification and the claim about linear approximation now follow from \eqref{eq:critical}.
\end{proof}

The threshold has a consequence for prediction of individual steps. For example, the difference of $B$ at index $i$ tests membership of $i+1$ in $\Bt$.

\begin{corollary}\label{cor:loss}
There exists $h>0$ with the following property. Let $w=pa+qb+rc$ with $2p+q+3r\ne0$, or $w=pA+qB+rC$ with $p,q,r$ not all equal. For every base $k\ge2$, every $k$-regular $v$ and every $D_0\ge0$, there exists an $N\ge1$ such that
\[
            \sum_{i=0}^{N-1}|\Delta w_i-v(i)|>D_0 N^h .
\]
\end{corollary}
\begin{proof}
Take $h=\sigma/2$. For a regular $v$, its partial sums $Sv(n)=\sum_{i<n}v(i)$ are regular. Indeed if $V$ is a digit-stable space containing $v$ and $T_dv(n)=v(kn+d)$, then
\[
               T_d(Sv)=\sum_{j<k} S(T_jv)+\sum_{j<d} T_jv.
\]
Hence $V+SV$ is finite-dimensional and digit-stable when $V$ is. Failure of the asserted bound for fixed $w,v,D_0$ would make $w(0)+Sv$ an approximant to $w$ with error $O(n^{\sigma/2})$, contradicting Theorem~\ref{th:power} at $t=\sigma$.
\end{proof}

\section*{Formal proofs and reproducibility}
\addcontentsline{toc}{section}{Formal proofs and reproducibility}
The \href{\repo}{companion repository} contains the Lean~4.36.0 sources, pinned Mathlib dependencies, and an integer replay of the finite proof. The links below point to the original Goldbach files where available and to the supplementary proofs otherwise. The supplementary proofs construct the unique triple from the same finite minima used in both gap arguments and the approximation theorem. The analytic proof in Lean uses the coarser bound $20$ for the gaps of $b$, where the text uses Lemma~\ref{lem:cap}. The rank of a column at $n$ can be computed using indices $i<n$ because its $i$th entry is at least $i+1$.

The \href{\code/Audit.lean\#L1-L41}{axiom audit} permits only propositional extensionality, classical choice and the quotient soundness principle. The audit covers $1\,976$ theorem declarations in $168$ modules. The Python replay is optional. No SAT solver is required to verify the proof. The comparison with Leshner in Section~\ref{sec:osc} is included for context and is outside the formal proof.

\begingroup\small
\setlength{\tabcolsep}{0pt}
\begin{center}
\begin{tabular}{@{}p{.26\linewidth}p{.74\linewidth}@{}}
\toprule
Result & Lean proofs and computational data\\
\midrule
Theorem~\ref{th:gap} &
\lean{\code/Paper/Construction}{L1-L92}{Construction and uniqueness},
\lean{\paired}{L370-L383}{paired lower bound},
\lean{\code/Paper/Example}{L45-L53}{worked example},
\lean{\code/Paper}{L13-L32}{all three conjectures},
\lean{\third}{L134-L157}{independent proof for $c$}.\\[3pt]
Section~\ref{sec:local} &
\lean{\third/Sequence}{L24-L157}{Greedy partition},
\lean{\third/Sequence}{L181-L253}{doubling rules},
\lean{\paired/ProofSteps}{L23-L135}{gap bounds},
\lean{\code/Paper/Transfer}{L10-L106}{two-to-one transfer},
\lean{\code/Paper/Density}{L15-L71}{prefix counts}.\\[3pt]
Lemma~\ref{lem:maps} &
\lean{\paired/ProofSteps}{L174-L248}{Sources of sums},
\lean{\paired/ProofSteps}{L288-L525}{validity of premises},
\lean{\third/Resolution}{L27-L48}{resolution},
\lean{\paired/ProofSteps}{L580-L650}{block verification},
\lean{\paired}{L92-L365}{contradiction},
\lean{\third/Premises}{L170-L209}{affine counting}.\\[3pt]
Section~\ref{sec:osc} &
\lean{\digit/Counts}{L240-L353}{Count errors},
\lean{\digit/Counts}{L470-L598}{ten samples},
\lean{\digit/Certificate}{L79-L119}{normal equation},
\lean{\digit/Certificate}{L198-L217}{weights},
\lean{\digit/Certificate}{L518-L552}{lattice estimate},
\lean{\digit/Certificate}{L706-L832}{truncation},
\lean{\digit/Counts}{L620-L657}{excursions},
\lean{\digit/Sampling}{L37-L80}{modulus},
\lean{\digit/Approximation}{L283-L308}{critical exponent}.\\[3pt]
Section~\ref{sec:digital} &
\lean{\digit/Profiles}{L63-L79}{Quotient eigenvector},
\lean{\digit/Profiles}{L210-L362}{scaling limit},
\lean{\digit/Approximation}{L16-L85}{regular approximant},
\lean{\digit/Character}{L101-L178}{adjoint equation},
\lean{\digit/Character}{L204-L299}{characters},
\lean{\digit/Character}{L311-L492}{independence of translates},
\lean{\digit/Approximation}{L198-L203}{reflection}.\\[3pt]
Theorem~\ref{th:power} &
\lean{\digit/Sampling}{L482-L569}{Half-scale independence},
\lean{\digit/Sampling}{L126-L195}{sampling},
\lean{\digit/Approximation}{L234-L271}{iteration},
\lean{\digit/Transition}{L39-L75}{rows},
\lean{\digit/Transition}{L86-L149}{counts},
\lean{\digit}{L4-L33}{common exponent},
\lean{\code/Paper/Trends}{L11-L68}{linear predictors}.\\[3pt]
Corollary~\ref{cor:loss} &
\lean{\digit/Sampling}{L271-L304}{Closure under partial sums},
\lean{\code/Paper/Loss}{L9-L57}{cumulative error}.\\
\bottomrule
\end{tabular}
\end{center}
\endgroup
The table links to the first versions of the resolution and counting lemmas in the proof for $c$. The paired proof reuses them in a separate namespace, with its own copies of the \href{\paired/Setup.lean\#L270-L294}{sum rule}, \href{\paired/Setup.lean\#L380-L412}{resolution rule} and \href{\paired/Setup.lean\#L593-L632}{counting lemma}.

\par\bigskip\noindent\textbf{Acknowledgments.}\quad
I thank Our Goldbach Community for the infrastructure for sharing and checking formal proofs, Clark Kimberling for posing the questions, and the OEIS contributors for preserving the original formulation. Robert Leshner's public proof helped clarify the role of the counting function.

\par\bigskip\noindent\textbf{Use of AI.}\quad
OpenAI models in Codex developed the mathematical arguments, prepared the computational proofs and Lean formalization, searched the literature and drafted this article. Additional AI agents reviewed the reasoning, references, formal statements and exposition.

\section*{References}
\addcontentsline{toc}{section}{References}
\begingroup\small
\begin{list}{}{\setlength{\labelwidth}{1.8em}\setlength{\leftmargin}{2.35em}%
\setlength{\labelsep}{.55em}\setlength{\itemsep}{4pt}\setlength{\parsep}{0pt}}
\entry{1}{C.~Kimberling. \href{https://oeis.org/A299634}{A299634},
\href{https://oeis.org/A299635}{A299635} and
\href{https://oeis.org/A299636}{A299636}. \emph{The On-Line Encyclopedia of Integer Sequences}, 17 April 2018. See the \href{https://github.com/oeis/oeisdata/blob/68e507827919acaee9083f6f70bef6baa912ae51/seq/A299/A299634.seq\#L14-L24}{conjectures in the comments}.}
\entry{2}{C.~Kimberling and P.~J.~C.~Moses. \href{https://www.mathstat.dal.ca/FQ/Papers1/57-5/kimberling-moses.pdf\#page=13}{Linear complementary equations and systems}. \emph{Fibonacci Quart.} \textbf{57} (2019), no.~5, 96--110, Table~9 on p.~108.}
\entry{3}{R.~Leshner. \href{https://github.com/lefttosolve2/open-math-agents/pull/43430}{\texttt{oeis-a299634}}. Proof of the three two-sided discrepancy conjectures for A299634--A299636. Open Math Agents, contribution 43430, 28 November 2026. \href{https://github.com/lefttosolve2/open-math-agents/blob/1331c7edf152c8ad4d92852d4d6be317ce6df20b/proofs/oeis-a299634.lean\#L1-L10}{Lean source}, \href{https://github.com/lefttosolve2/open-math-agents/blob/1331c7edf152c8ad4d92852d4d6be317ce6df20b/proofs/oeis-a299634.lean\#L405-L422}{residual}, \href{https://github.com/lefttosolve2/open-math-agents/blob/1331c7edf152c8ad4d92852d4d6be317ce6df20b/proofs/oeis-a299634.lean\#L493-L544}{window bound} and \href{https://github.com/lefttosolve2/open-math-agents/blob/1331c7edf152c8ad4d92852d4d6be317ce6df20b/proofs/oeis-a299634.lean\#L1934-L1958}{finite estimates}.}
\entry{4}{R.~Fokkink and G.~Joshi. \href{https://math.colgate.edu/~integers/aa24/aa24.pdf}{Anti-recurrence sequences}. \emph{Integers} \textbf{26} (2026), Paper A24.}
\entry{5}{A.~Ashburn. \href{https://arxiv.org/abs/2611.36931}{Kimberling's linear complementary equations: automatic structure and exact bounds}. arXiv:2611.36931 (2026), Theorem~10.}
\entry{6}{J.-P.~Allouche and J.~Shallit. \href{https://doi.org/10.1016/0304-3975(92)90001-V}{The ring of $k$-regular sequences}. \emph{Theoret. Comput. Sci.} \textbf{98} (1992), 163--197.}
\entry{7}{C.~Heuberger and D.~Krenn. \href{https://doi.org/10.1007/s00453-019-00631-3}{Asymptotic analysis of regular sequences}. \emph{Algorithmica} \textbf{82} (2020), 429--508.}
\end{list}
\endgroup
\end{document}